\documentclass[11pt]{article}
\usepackage[letterpaper,left=0.96in,right=0.96in,top=0.83in,bottom=0.86in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{graphicx,xcolor}
\definecolor{slate}{HTML}{203546}\definecolor{deepteal}{HTML}{14685E}
\usepackage[colorlinks=true,allcolors=deepteal]{hyperref}
\hypersetup{pdftitle={Separated positive defects can violate the Gaussian energy sign on a scalar-field circle},
  pdfauthor={Mark Gladden (EQP AI)},pdfsubject={Mathematical physics: conditional finite-volume sign violation}}
\newcommand{\plate}[3]{\begin{figure}[htbp]\centering\includegraphics[width=\linewidth]{figures/#1.pdf}\caption{#2}\label{#3}\end{figure}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T_L}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathcal N}\newcommand{\D}{\mathcal D}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\wk}[1]{\mathopen{:}#1\mathclose{:}}
\newcommand{\av}[1]{\langle #1\rangle}
\title{\bfseries Separated positive defects can violate the Gaussian energy sign on a scalar-field circle}
\author{Mark Gladden\\[-2pt]\small EQP AI}\date{}
\begin{document}
\noindent{\sffamily\bfseries\large\color{deepteal}MATHEMATICAL PHYSICS}\par\vspace{6pt}
\noindent{\LARGE\bfseries\color{slate} Separated positive defects can violate the Gaussian energy sign on a scalar-field circle\par}\vspace{6pt}
\noindent{\large Mark Gladden}\quad{\small EQP AI}\par\vspace{5pt}
\noindent{\color{deepteal}\rule{\linewidth}{0.8pt}}\par
\begin{abstract}
A free scalar field obeys an alternating sign rule for the irreducible vacuum energy of separated positive potentials. We give a conditional continuum result for a stabilized interacting scalar field on a fixed circle: inside any prescribed open interval, arbitrarily large finite numbers of disjoint smooth positive quadratic defects violate the Gaussian sign throughout a sufficiently small box of independent positive strengths. We specify the finite-volume construction inputs, including the periodic ultraviolet approximation and the ground-state realization for spatially varying sources. A signed-source stability bound and analyticity force wrong signs for some repeated-source derivatives. To turn them into separated defects, we prove that bounded weak-star convergence of profiles implies norm convergence of Wick-square source forms, interlace disjoint masks, and extract one connected bump of each color by multilinearity. The proof does not identify the first violating order or a uniform separation or signal size.
\end{abstract}

\section{The observable and the question}
Place several small stiffness-changing pins on a one-dimensional ring. Measuring the energy with every subset of pins lets one subtract all contributions involving fewer than the full set. To be precise, write $E_b[v]$ for the vacuum energy with background $b$ and added source $v$, and set
\begin{equation}\label{eq:diff}
 \D_n(v_1,\ldots,v_n)=\sum_{S\subseteq\{1,\ldots,n\}}(-1)^{n-|S|}
 E_b\Big[\sum_{i\in S}v_i\Big].
\end{equation}
For the free benchmark take zero background: the massive free stiffness is strictly positive. For this scalar with its positive heat kernel, the irreducible energy obeys $(-1)^{n+1}\D_n\ge0$ for disjoint nonnegative local potentials, $n\ge2$. Schaden gives the massless potential-scattering argument~\cite[Sec.~3]{schaden}; on the massive circle the heat kernel sums positive winding contributions and the mass adds a positive proper-time factor. In either case, inclusion--exclusion leaves a positive loop weight times $\prod_i(1-e^{-\int v_i})$, with the common sign coming from the energy kernel. We ask about an interacting \emph{bulk}, not about changing the geometry or choosing more complicated defects in a free bulk. Two pins give a nonpositive difference, three a nonnegative difference; we do not propose a universal order at which this changes.

The exclusion of $n=1$ matters. For one free oscillator of frequency $\omega$, a normal-ordered quadratic source gives the energy shift
$(\sqrt{\omega^2+2v}-\omega)/2-v/(2\omega)<0$ for $v>0$.
Wick subtraction is affine in the source and thus cancels exactly in \eqref{eq:diff} for $n\ge2$. A purely local source counterterm cancels there as well on disjoint supports (pointwise at most one source is present). We use the physical, affine Wick source throughout; no such subtraction is made in the repeated-source derivative argument.

\smallskip\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Finite-circle conclusion relative to construction inputs]\label{thm:main}
Fix $L,m>0$, an even real polynomial $P$ of degree $2p\ge4$ with positive leading coefficient, and a bounded real background $b$ on $\T=\R/L\Z$. Take the Wick-polynomial circle realization specified in Section~\ref{sec:input}, under inputs (C1)--(C2) there. For each nonempty open interval $U\subset\T$ and each $N_0$ there exist $n\ge\max(2,N_0)$, nonnegative smooth nonzero functions $h_1,\ldots,h_n$, and $\delta>0$, such that:
\begin{enumerate}
\item each support is a closed interval inside $U$, and distinct supports are a positive distance apart;
\item $(-1)^{n+1}\D_n(t_1 h_1,\ldots,t_n h_n)<0$ whenever $0<t_i<\delta$ for every $i$.
\end{enumerate}
The vacuum energies refer to the cutoff-removed theory. The orders are unbounded, not necessarily all orders beyond a threshold.
\end{theorem}
\end{minipage}\par

There are two independent obstacles. A collective pin counted $n$ times need not give $n$ different pins. And a sign found in a finite spectral projection need not survive its removal. Sections~\ref{sec:stability}--\ref{sec:forcing} work with the renormalized one-source energy. Section~\ref{sec:masks} then transfers a strict sign through a norm on actual continuum source forms, not a conjectured pointwise correlation density.

\plate{conditional-construction}{\textbf{How the conditional result is obtained.} The upper band identifies the construction hypotheses. Steps 1--3 are deductions at fixed circle size and positive mass. The order of the derivative may vary; the diagram does not supply a first violating order.}{fig:logic}

\section{Which construction results are used?}\label{sec:input}
Let $\omega_k=(m^2+(2\pi k/L)^2)^{1/2}$ and $H_0=d\Gamma(\omega)$ on symmetric Fock space. Write $\N=d\Gamma(1)$. Wick ordering is relative to the reference vacuum. In its Gaussian probability-space realization $(\Omega,\mu)$ let
\[
 Q(g)=\int_{\T}g(x)\wk{\phi(x)^2}\,dx,\qquad
 V_b=\int_{\T}\wk{P(\phi(x))}\,dx+Q(b),\qquad H_b=H_0+V_b .
\]
Products are defined by Wick limits; the pointwise field need not exist. We set $E_b[v]=\inf\sigma(H_{b+v})$. Here are the input statements. We separate them from the deductions below because the available primary results do not state the entire inhomogeneous circle theorem as one package.

\par\medskip\noindent\begin{minipage}{\linewidth}\textbf{(C1) Periodic Wick cutoff estimate.}\quad
Use a fixed Fourier ultraviolet cutoff at scale $K\ge2$ and Wick order the cutoff polynomials at their own variances $c_K\le C(1+\log K)$. For $V_b$ and for each fixed bounded real source profile $g$ used below (including the masks and individual components), the limiting Gaussian Wick multiplications exist, and the error of each cutoff is $O(K^{-\epsilon})$ in $L^2(\mu)$ for some $\epsilon>0$. Constants may depend on $L,m,P,b,g$; no uniform exponent over all choices of masks is required. Gaussian chaos of degree at most $2p$ upgrades each such estimate to $C(q-1)^p K^{-\epsilon}$ in $L^q$, $q\ge2$. Linearity gives the extra factor $1+|s|$ for $V_b+sQ(f)$ for any one fixed $f$. Thus the input is a fixed-profile rate, not a bound presupposing the desired uniform control in $s$.
\end{minipage}\par

\par\medskip\noindent\begin{minipage}{\linewidth}\textbf{(C2) Real circle realization.}\quad 
For each $b+sf$, $s\in\R$, and each real finite linear combination of the source increments at baseline $b$, the physical Hamiltonian is the closure of $H_0$ plus the indicated Gaussian Wick multiplication (the Nelson construction). Its ground state is simple. The free Fock vacuum and the constant-mode one-particle state are admissible trial vectors with their canonical Wick expectations. The multiplication and Fock Wick-square conventions agree on the common core described below; the cutoff comparison after \eqref{eq:wick} makes this compatibility explicit. No simplicity or uniform gap for \emph{complex} sources is an input.

\end{minipage}\par
\paragraph{What the cited results verify.}
G\'erard--J\"akel~\cite[Sec.~5.2, Prop.~5.4 and (5.10)]{gj} construct the circle Hamiltonian for a homogeneous polynomial, prove free-energy form domination, and obtain compact resolvent and a unique vacuum. In particular this citation is not, by itself, a theorem for every bounded inhomogeneous $b$. G\'erard--Panati~\cite[Thms.~2.3, 2.6 and 2.9]{gp} give the abstract hypercontractive construction, its \emph{logarithmic} moment lower bound, and an operator core for contractive semigroups. Their spatial Wick kernel estimates (Lem.~6.2) and cutoff bounds (Sec.~7) are for the real line. We use the abstract theorems, but retain the weighted \emph{periodic} rate (C1) and the inhomogeneous realization/simplicity in (C2) as explicit construction hypotheses. We do not infer them from a numerical cutoff.

\paragraph{The form core and its use.}
Theorem~2.6 of~\cite{gp} applies to $e^{-ta\omega}$ for every $a>0$: it is a real contraction and its norm is at most $e^{-tam}$. Second quantization gives $L^q$ contractivity, and a contraction $L^2\to L^4$ for sufficiently large $t$. Each real multiplication $V$ here is in $L^4$ by (C1) and has $e^{-dV}\in L^1$ for every $d>0$ by the tail estimate below (for a fixed source combination, absorb it in the background). In Theorem~2.9 of~\cite{gp} choose $p_0=q=4$. The space $\mathcal C=\mathcal A(H_0)\cap L^4(\mu)$, with $\mathcal A$ the analytic vectors, is an operator core for every real sum $aH_0+V$: rescaling by fixed $a>0$ does not change the analytic vectors. By H\"older, $Vu\in L^2$ for $u\in\mathcal C$. The closure is the one in Theorem~2.3(i); for $a=1$ its physical identification is (C2). An operator core of a lower-bounded operator is also a form core. On this common core the real sums can therefore be compared before taking closures. A small form perturbation gives equivalent shifted form norms there, hence the same completed form as the physical perturbed sum. This last equivalence is local; no common global operator domain is claimed.

\section{Stability at negative as well as positive source}\label{sec:stability}
Fix a nonzero smooth $f\ge0$ supported in $U$, positive on the interior of a single interval. Write $E(s)=E_b[sf]$ and $V_s=V_b+sQ(f)$. The estimates below leave $b$ fixed. Put $\alpha=p/(p-1)$ and $r=|s|$.
\begin{lemma}\label{lem:tail}
Under (C1), for each fixed $d>0$,
\[
 \log\int e^{-dV_s}\,d\mu\le C_d\{1+r^\alpha+\log^p(2+r)\}.
\]
Consequently $E(s)$ is bounded below by minus a polynomial in $r$.
\end{lemma}
\begin{proof}
The leading ordinary power in the cutoff Wick polynomial has a fixed positive coefficient. Every lower power produced by Wick contractions costs at most a constant times $1+c_K^p$ when absorbed by Young's inequality into a small fixed portion of this leading power. Indeed, for a degree-$j$ monomial with $\ell$ contractions the product $c_K^\ell |y|^{j-2\ell}$ has weighted degree $j\le 2p$ on assigning weight two to $c_K$. The coefficient $r$ of the quadratic term costs $C(1+r^\alpha)$, including $r c_K\le C(r^\alpha+c_K^p)$. Integration over the fixed circle yields
\[
 V_{s,K}\ge -A_r-C(1+\log K)^p,\qquad A_r=C(1+r^\alpha).
\]
By (C1), $\|V_{s,K}-V_s\|_q\le C(1+r)q^p K^{-\epsilon}$ for $q\ge2$. For $t$ large select $K=\lfloor\exp(c t^{1/p})\rfloor$, $c$ small enough that the logarithmic term is at most $t/2$. Markov's inequality with $q=t$ then gives
\[
 \mu(V_s<-A_r-t)\le
 [C(1+r)t^{p-1} e^{-c' t^{1/p}}]^t .
\]
For $t\ge T_r=C'[1+\log(2+r)]^p$ the right side is at most $\exp(-c''t^{1+1/p})$, enlarging constants once. Integrating the exponential lower tail up to $T_r$ with the trivial probability bound, and thereafter against this superexponential tail, gives the stated logarithmic bound. Precisely, for fixed $a>0$, Theorem~2.3(ii) of~\cite{gp} gives $aH_0+V_s\ge-c_a-\log\|e^{-d_aV_s}\|_1$ with $d_a>0$ and $c_a$ determined by the free semigroup, not by $s$. Apply the moment bound at $d=d_a$; it is the logarithm, not the moment itself, that has polynomial growth.
\end{proof}
For every real baseline $\tilde b$ here, split off $aH_0$, $0<a<1$, and apply the same stability to $(1-a)H_0+V_{\tilde b}$. Comparison on the preceding form core gives
\begin{equation}\label{eq:dom}
 H_{\tilde b}\ge aH_0-C_{\tilde b,a},\qquad
 H_{\tilde b}+c\ge c'(\N+1).
\end{equation}
These are form inequalities: closure embeds the shifted $H_{\tilde b}$ form domain continuously into $D(H_0^{1/2})$. The latter embeds compactly in Fock space (only finitely many occupation vectors lie below any fixed free energy), so the interacting resolvent is compact.

\section{Analytic source dependence and a forced sign}\label{sec:forcing}
Normalize Fourier coefficients by circle averages. Define
\[
 B_r=\sum_{k\in\Z}\frac{1}{\omega_k\omega_{k-r}},\qquad
 \eta(g)^2=\sum_{r\in\Z}|\widehat g(r)|^2 B_r .
\]
In the creation/annihilation expansion of $Q(g)$ the number-preserving and pair kernels are constant multiples of $\widehat g(k-l)/\sqrt{\omega_k\omega_l}$ and $\widehat g(k+l)/\sqrt{\omega_k\omega_l}$. Their Hilbert--Schmidt norms are bounded by $C\eta(g)$: sum squares first along each $k-l$ or $k+l$; $\omega$ is even. On sector $j$, a number-preserving term has norm at most $j$ times its one-particle operator norm and a pair creation has norm at most $\sqrt{(j+1)(j+2)}$ times its kernel norm. The adjoint handles pair annihilation. Thus
\begin{equation}\label{eq:wick}
 \|(\N+1)^{-1/2}Q(g)(\N+1)^{-1/2}\|\le C\eta(g).
\end{equation}
For a fixed $g$, cutting off the two legs of these Hilbert--Schmidt kernels converges in their squared-sum norm by dominated convergence. The sector estimate thus gives convergence of cutoff forms in the norm in \eqref{eq:wick}. On $u,v\in\mathcal C$, the same cutoff multiplication converges in matrix elements by (C1) and $\|\bar u v\|_2\le\|u\|_4\|v\|_4$. The finite-cutoff Wick expressions agree; hence both limits give the same form on $\mathcal C$. Together with \eqref{eq:dom}, this bounds the source between inverse square roots of a shifted baseline Hamiltonian. Small complex changes in the source give closed sectorial forms with the same form domain. A contour around the isolated simple ground eigenvalue gives a locally holomorphic eigenvalue; the real branch is the vacuum energy by the common form core and the isolated gap (small real perturbations preserve the isolated bottom of the spectrum). Applying this at each real $s$ proves real analyticity of $E(s)$ on $\R$. We give the quantitative contour argument in Section~\ref{sec:masks}.

\begin{lemma}\label{lem:poly}
The function $E$ is not a polynomial.
\end{lemma}
\begin{proof}
For $s\ge0$, compare on $\mathcal C$: the expectation of the physical $H_{b+sf}$ is bounded below by that of $aH_0+sQ(f)-C$, by \eqref{eq:dom} at the \emph{fixed} baseline $b$. A scalar lower bound on this core bounds the physical energy at every $s$, without identifying large-$s$ form domains. Put $F=\|f\|_\infty$. The required scalar bound comes from comparing free energies for $sf$ and $sF$. For clarity, this is \emph{not} positivity of the operator $\wk{\phi^2}$. In finitely many Fourier modes the variation of the free ground energy in a positive direction $h$ at potential $v\ge0$ is
\[
 \tfrac12\Tr\!\left[\left((\omega^2+2v/a)^{-1/2}-\omega^{-1}\right)h\right]\le0 .
\]
This follows by differentiating the trace of the matrix square root and its Wick subtraction. The operator inequality uses monotone decrease of $x^{-1/2}$, not simultaneous diagonalization. Fourier compression preserves $0\le sf\le sF$. Equivalently the bound passes to the full free quadratic form on finite Fourier-mode finite-particle vectors: modes outside their support are in the reference vacuum, so the normal-ordered expectations agree with those of the compression, and the constant-source truncated lower bounds are bounded below by the full sum. The free-form inequality extends by density on the free form domain: \eqref{eq:wick} and $H_0\ge m\N$ ensure continuity there. For constant source the mode sum is
\[
 G_a[sF]:=\tfrac12\sum_{k\in\Z}
  \left[\sqrt{a^2\omega_k^2+2asF}-a\omega_k-sF/\omega_k\right].
\]
Every summand is nonpositive. Up to $|k|\le C\sqrt{1+s}$ the subtracted linear term costs at most $Cs\sum\omega_k^{-1}$; above it the square-root remainder costs at most $Cs^2\sum\omega_k^{-3}$. Hence $E(s)\ge -C[1+s\log(2+s)]$. The free vacuum trial has zero Wick-square expectation, so $E(s)\le C$. Any polynomial satisfying both bounds on the positive half-line is at most affine. If $E(s)=A+Bs$ on $\R$, a fixed normalized trial $\psi$ gives $A+Bs\le\langle H_b\rangle_\psi+s\langle Q(f)\rangle_\psi$ for all real $s$. Both limits force $B=\langle Q(f)\rangle_\psi$. This is zero on the vacuum but positive on the constant-mode one-particle state, since $\int f>0$. These two trials contradict affinity.
\end{proof}

Fix any $s_0\in\R$. If $a_n=(-1)^{n+1}E^{(n)}(s_0)/n!$ were nonnegative for every $n\ge n_0$, the Taylor series of
\[
 E(s_0)-E(s_0-z)-\sum_{1\le n<n_0}a_n z^n
\]
would have nonnegative coefficients. Pringsheim's theorem would put a singularity on the positive real axis if its radius were finite. The real-analytic germ, continued along that axis, agrees on the interval inside the disk and extends across the proposed singularity. Hence the series is entire. Along the positive real axis its growth is bounded above by a polynomial, by Lemma~\ref{lem:tail} and the finite subtraction. Each positive coefficient of higher degree would separately contradict that bound. The tail and then $E$ must be polynomial, contrary to Lemma~\ref{lem:poly}. There are therefore arbitrarily large finite $n$ with $a_n<0$. We now take $s_0=0$; since the background was arbitrary this loses nothing. This is still only a repeated-source conclusion.

\section{From a repeated source to separated defects}\label{sec:masks}
The spatial dimension enters here. The sequence $(\omega_k^{-1})_{k\in\Z}$ lies in $\ell^2$. Its inner products with its translates are $B_r$, so they are bounded and tend to zero as $|r|\to\infty$ (approximate by a finite sequence). If $g_j$ is bounded in $L^\infty$ and converges weak-star to zero, each fixed Fourier coefficient goes to zero. Parseval bounds the tail by $(\sup_{|r|>R} B_r)\sup_j\|g_j\|_{L^2(dx/L)}^2$. Thus $\eta(g_j)\to0$. With $T=H_b+c\ge1$, \eqref{eq:dom}--\eqref{eq:wick} give
\begin{equation}\label{eq:compact}
 \|T^{-1/2}Q(g_j)T^{-1/2}\|\longrightarrow0.
\end{equation}
This is compactness of the \emph{source map} on bounded weak-star converging sequences. It does not assert that each $Q(g)$ is compact, or that derivatives have contact-free pointwise kernels.

Fix one of the offending orders $n$. In the open unit cell $(0,1)$ choose smooth, nonnegative bumps $w_i$ with closed interval supports separated from each other and the endpoints, positive in their interiors; extend periodically with period one, with averages $\theta_i>0$. Set $g_{i,M}(x)=f(x)w_i(Mx/L)$ for integers $M\ge1$. For fixed $M$ the colors do not overlap. For $M\to\infty$, periodic averaging gives $g_{i,M}\stackrel{*}{\rightharpoonup}\theta_i f$; this follows first for trigonometric polynomials by integration of the oscillating modes against an $L^1$ test, then by uniform approximation. Let $A_{i,M}=T^{-1/2}Q(g_{i,M})T^{-1/2}$. By \eqref{eq:compact}, $A_{i,M}\to\theta_i A_f$ in norm.

\plate{interlacing-masks}{\textbf{How one profile becomes separate pins.} On an unrolled interval, each colored row shows a different periodic mask times the same smooth envelope $f$. Vertical guides mark period boundaries; the open gaps separate the supports. The lower strip illustrates the geometry of a single component from each row, not a computed sign witness. Three colors and four periods are drawn only for legibility.}{fig:masks}

\paragraph{Why complex eigenvalues, not just real energies, converge.}
Choose a circle $\Gamma$ enclosing only $E_b[0]$ in the spectrum of $H_b$. On $\Gamma$, the middle factor of the form-resolvent is the inverse of
\[
 I-(z+c)T^{-1}+\sum_i t_i A_{i,M}.
\]
At $t=0$ its inverse is uniformly bounded on the contour, by spectral calculus. The $A_{i,M}$ are uniformly bounded for these fixed $n$; a single sufficiently small complex polydisc in $t$ therefore gives a convergent, uniform Neumann expansion. Sandwiching by $T^{-1/2}$ yields norm convergence of the perturbed resolvents to those with profiles $\theta_i f$, uniformly on the contour and on a smaller closed polydisc. The Riesz projection $P_M$ and its first spectral moment $S_M$ converge by contour integration (with the usual sign for $(H-z)^{-1}$). They are close to the unperturbed rank-one projection and its moment. In particular $P_M$ has rank one and the eigenvalue is $\av{\Omega_b,S_M\Omega_b}/\av{\Omega_b,P_M\Omega_b}$ with the denominator bounded away from zero, where $\Omega_b$ is the baseline normalized vacuum. This proves local uniform convergence of the eigenvalues to $E(\sum_i\theta_i t_i)$, interpreted through its holomorphic germ. At real sufficiently small $t$ the form norm comparison and the min--max principle identify the enclosed eigenvalue as the ground energy. Applying the multivariable Cauchy formula at zero now gives
\[
 \partial_1\cdots\partial_n E_b\Big[\sum_i t_i g_{i,M}\Big]\Big|_{t=0}
 \longrightarrow E^{(n)}(0)\prod_i\theta_i .
\]
Indeed for real $t$, with $\rho=\|\sum_i t_i A_{i,M}\|$, the shifted perturbed form lies between $(1-\rho)T$ and $(1+\rho)T$. Thus the bottom remains inside $\Gamma$ and the second level outside it on shrinking the polydisc. No polydisc or gap uniform in $n$ is needed. The strict sign on the right persists at some finite $M$.

\paragraph{Why a single connected pin suffices for each color.}
At that $M$, $g_{i,M}$ is a finite sum of nonnegative smooth bumps with interval supports: restrict the mask to each period and extend by zero across the gaps. Take the spatial coordinate seam in the open complement of $\operatorname{supp} f$, with this origin used for the masks. Intersecting these copied intervals with the single interval where $f>0$ gives intervals after discarding zero terms. The mixed derivative is multilinear in its source directions (equivalently expand the analytic function in the amplitudes of the finite component list). Its strictly wrong-signed value for the colored sums is a finite sum of values over tuples with one component per color. At least one tuple has the strict wrong sign. Its supports are positively separated and lie in $U$. Call the selected functions $h_i$. For $F_h(t)=E_b[\sum_i t_i h_i]$, analyticity gives a $\delta>0$ such that $(-1)^{n+1}\partial_1\cdots\partial_nF_h(u)<0$ on $[0,\delta]^n$. Iterated integration from $0$ to each $t_i$ gives $(-1)^{n+1}\D_n(t_1h_1,\ldots,t_nh_n)<0$ whenever every $0<t_i<\delta$; no fixed ratios of strengths are required. This proves Theorem~\ref{thm:main}.

\section{Checks, predecessors and limits}
\paragraph{Replaying the source-norm plot.}
Set $L=2\pi$, $m=1$. At $u\in\R/\Z$ let $y=10d$, where $d$ is the signed representative of $u-1/6$ in $[-1/2,1/2)$. Take the peak-one mask $w(u)=\exp(1-1/(1-y^2))$ for $|y|<1$ and zero otherwise. For the mean-zero profile $w(Mx/L)-\int_0^1 w$, only nonzero mask harmonics enter. The script uses the discrete circle averages
\[
 c_\ell=N^{-1}\sum_{a=0}^{N-1}w(a/N)e^{-2\pi i\ell a/N},\qquad N=65\,536.
\]
With $K=262\,144$, $\omega_k=\sqrt{1+k^2}$, its ten plotted values are $\sqrt{S_M}$ for $M=2^j$, $0\le j\le9$, where
\[
 S_M=2\sum_{\ell=1}^{256}|c_\ell|^2 B^{(K)}_{M\ell},\qquad
 B_r^{(K)}=\sum_{\substack{|k|\le K\\|k-r|\le K}}(\omega_k\omega_{k-r})^{-1}.
\]
Both propagator indices are cut off. For $|r|\le R=256M<K$, the omitted terms with $|k|>K$ total at most $2\sum_{n>K}(n-R)^{-2}\le2/(K-R)$; the same estimate with the roles of the two indices exchanged covers $|k-r|>K$. Thus replacing $B_r^{(K)}$ by $B_r$ in $S_M$ increases it by at most $[4/(K-R)]\,2\sum_{\ell=1}^{256}|c_\ell|^2$. At $M=512$ this bound rounds to $2.56\times10^{-6}$. It concerns the squared norm at the retained, sampled coefficients, not the Fourier tail, sampling error, or roundoff.

\plate{finite-norm-control}{\textbf{A finite check of the explicit source norm.} Dots are the ten computed frequencies $M=2^j$, $0\leq j\leq9$; connecting segments guide the eye. The plotted quantity is a truncated $\eta$, not an interacting-energy derivative or a continuum error certificate.}{fig:control}
The editable supplement contains \path{calculations/source_compactness.py}, the ten rows in \path{reference-values/source_compactness.json}, and the plotter \path{figures/make_figures.py}. The plot is a numerical check on the weight, not a measurement of an interacting energy.

\paragraph{Finite oscillator controls.}
Use $\hbar=1$ and local kinetic energy $p_q^2/2$. For $p_q^2/2+s q^2+q^4$ at $s=0$, the ninth Taylor coefficient in an added quadratic potential is about $-3.29\times10^{-8}$ in harmonic bases of frequency 2 and dimensions 80, 120 and 180 (\path{calculations/mass_response.py} forms powers after truncating $q,p_q$). This calculation reproduces a published number. In Janke and Kleinert's normalization~\cite[Eqs.~(1), (12) and Table~I]{jk}, $g/4=1$ and $\omega^2=2s$, so the ninth coefficient here is $2^9\alpha_9$, with $\alpha_9=-0.000000000064215331954$ as tabulated. The agreement tests the finite computation, not a separated continuum sign. See also~\cite{skala} for strong-coupling coefficients and~\cite{eg} for analytic continuation of the quartic-oscillator eigenvalues.

In a triangle with springs $(J/2)\sum_{i<j}(q_i-q_j)^2$, local background $s q_i^2+gq_i^4$ and pins $h q_i^2$, $(J,s,g,h)=(10,-8,3,0.2)$ gives $\D_3\simeq-1.30923\times10^{-5}$ at local dimension 32 and basis frequency 5. The stable harmonic control $(10,1,0,0.2)$ gives $+4.75199\times10^{-5}$ at dimension 24 and frequency 4: it tests the sign class, not the effect of changing $g$ alone. Here local powers are formed in a basis eight states larger and then restricted; see \path{calculations/three_site.py} and \path{calculations/three_site_validate.py}. These are not rigorous enclosures. Indeed, hard projection of a \emph{harmonic} oscillator gives spurious first wrong orders $7,15,25,55$ at dimensions $4,6,8,12$, respectively (\path{calculations/free_control.py}). In the exact harmonic oscillator a sufficiently negative source destroys stability, so analyticity along the whole real axis fails. The six replay commands and their comparison tolerances are in \path{REBUILD.md} and \path{verify_controls.py}.

\paragraph{Which parts have precedents?}
For the Fr\"ohlich polaron, Das Sarma~\cite[Sec.~IV.2, Proposition]{ds} used the same analytic argument as in Section~\ref{sec:forcing}: remove a finite Taylor polynomial, apply Vivanti--Pringsheim at finite radius, and use polynomial growth to exclude an entire tail of one sign unless the energy is a polynomial. There the variable is the electron--phonon coupling. Here the real branch and growth estimates concern a local quadratic source in a fixed interacting field. Even a strict wrong sign in one direction does not give a wrong sign for disjoint pins; this is the role of the source-form limit and connected-component selection in Section~\ref{sec:masks}.

Glimm and Jaffe~\cite[Sec.~5, Thm.~5.2, Eq.~(5.9)]{glimm-jaffe} already bounded the energy of a localized Wick perturbation in a weak-coupling construction. For a quadratic source at fixed support their growth exponent is the same $p/(p-1)$ as here. That energy bound is not a periodic log-moment estimate and is not invoked to discharge (C1) or (C2). Guerra, Rosen and Simon~\cite[Part~I, p.~123; Part~II, Sec.~V.3]{grs} disproved proposed correlation inequalities for Wick powers. Thus a failure of Wick-power inequalities in general is not new; the observable here is the mixed finite difference of the static vacuum energy at separated positive mass sources.

Klein and Landau~\cite{kl} studied the Wick-square field and its correlation inequalities. Their result on the one-point expectation of the Wick square in a quartic model is distinct from a sign rule for every mixed derivative of a static vacuum energy. We do not claim historical priority over every possible consequence of that literature. The sign violation does rule out a fixed independent positive occupation measure representation $E[v]-E[0]=\int(1-e^{-\langle v,\ell\rangle})\,\nu(d\ell)$ with $\ell,\nu\ge0$, modulo terms canceled in \eqref{eq:diff}: expanding the finite difference gives the same product sign as the Gaussian benchmark. It does not rule out interacting probability measures, trajectory models in random environments, or positive path integrals generally.

The result is existential. It fixes the field before selecting $n$ and the pins. It gives no lower bound for their separation independent of $n$, no minimum signal, no computable first order, and no large-coupling sign. Neither an infinite-volume phase nor a nonzero-temperature trace is covered. Positivity-improving free heat kernels, not arbitrary Gaussian covariances, set the benchmark. No pointwise time-integrated kernel estimate or interchange of an indefinite derivative order with a cutoff is needed.

\par\medskip\noindent\begin{minipage}{\linewidth}\textbf{AI disclosure.}\quad
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. The original research used GPT-6 Astra XHigh, and its extension used GPT-6.1 Sol XHigh. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.
\end{minipage}\par

\end{document}